\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{braceleftBigg}{007B}
\fi
\usepackage[a4paper,margin=29mm,top=25mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{13506A}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Xuyang Peng},
  pdftitle={Positive Recursive Types and the Limits of System F-omega},
  pdfkeywords={recursive types, System F-omega, type assignment, lambda calculus, polymorphism, Lean 4}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\newcommand{\Fw}{F_\omega}
\newcommand{\Rec}{\mathsf{R}^{+}}
\newcommand{\Unf}{\mathsf{U}}
\newcommand{\Dir}{\mathsf{D}}
\newcommand{\ST}{\mathsf{S}}
\newcommand{\typ}{\operatorname{Typ}}
\newcommand{\fv}{\operatorname{FV}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\I}{\mathsf{I}}
\newcommand{\K}{\mathsf{K}}
\newcommand{\Q}{\mathsf{Q}}
\newcommand{\W}{\mathsf{W}}
\newcommand{\two}{\mathsf{2}}
\newcommand{\ty}[2]{\mathcal T_{#1}(#2)}
\newcommand{\gap}{\delta}
\newcommand{\N}{\mathbb N}
\newcommand{\cond}[2]{#1\preccurlyeq #2}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\title{Positive Recursive Types and\\the Limits of System \texorpdfstring{$\Fw$}{F-omega}}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We answer Problem~5 on the TLCA list by giving a closed pure
$\lambda$-term typable with positive recursive types but untypable
in System~$\Fw$. It has one $\beta$-redex and uses one fold and
one unfold of the strictly positive type $\mu p.(\iota\to p)$.
All three counts are optimal. Every term admitting a derivation
that uses each recursive type in at most one direction is typable
in $\Fw$. A nested call and a projection constrain the difference
between two right-spine lengths in a single declaration. For
nonempty lists of calls and projections we prove that every
integer satisfying all these constraints is realized at order one.
Lean~4 proofs cover the separation, the rule bounds and the
classification of the family.
\end{abstract}

\section{Introduction}

Can polymorphism at arbitrary finite kinds type every pure
$\lambda$-term that admits a typing with positive recursive types?
Urzyczyn posed this question in 1993~\cite{TLCA}. The terms are
compared literally, up to renaming bound variables. In particular,
a redex must receive a typing even if its contractum is easy to type.

Write $\I=\lambda u.u$ and $\K=\lambda u v.u$. Consider the term
\begin{equation}\label{eq:main}
 \begin{aligned}
   \W&=\lambda f.\,f\,(f\,(f\,a)\,b),\\
   M&=\lambda a b z.\,(\lambda x.\,z\,(x\I)\,(x\K))\,\W .
 \end{aligned}
\end{equation}
Here $a,b$ in the abbreviation $\W$ are bound by the initial
abstractions of $M$.

\begin{thm}[Separation]\label{thm:main}
The term $M$ is typable with positive recursive types and has no
typing in System~$\Fw$. Its unique $\beta$-redex contracts to give a
term typable in System~$F$.
\end{thm}

The positive typing takes only two changes of type. Put
\[
 T=\mu p.(\iota\to p),\qquad D=T\to T,\qquad
 a:T,\quad b:\iota,\quad z:T\to T\to T .
\]
We have $\I:D$. With $u:T$, fold $\lambda v.u:\iota\to T$ to
obtain $\K:D$ after abstracting $u$. With $f:D$, unfold $f(fa):T$
to $\iota\to T$. Thus $(f(fa))\,b:T$ and $\W:D\to T$.
Assigning $D\to T$ to $x$ gives
\[
 \vdash M:T\to\iota\to(T\to T\to T)\to T .
\]

In a proposed $\Fw$ typing, the two uses of $x$ share one
declaration for $\W$. Inside $\W$, the two arguments passed
back to $f$ are the unary call $f\,a$ and the binary call
$f\,(f\,a)\,b$. Outside $\W$, the two arguments passed to $x$
are the projections $\I$ and $\K$.
We show that the unary call paired with $\I$ forces the domain and
codomain in the declaration of $f$ to have equally long right
spines. The binary call paired with $\K$ forces the codomain spine
to be longer by one. These conclusions hold before the two uses of
$x$ specialize the declaration in potentially different ways.

\paragraph{Where the separation occurs.}
If a derivation uses only unfolding, System~$F$ suffices. If it may
also fold, but each individual recursive type is used in at most
one direction, we give a translation into $\Fw$. The typability
collapse theorem~\cite[Theorem~1.1]{Peng} then gives an order-one
typing. Our separation and the translation itself are independent
of that theorem. We exhibit a term requiring order one already
with a single fold. One fold and one unfold together take us
outside the entire hierarchy, even when every bound variable is used.

\paragraph{Earlier work.}
Mendler studied strong normalization for second-order calculi
with type constraints~\cite[Chapter~3]{Mendler}.
Urzyczyn~\cite[Theorem~5.1]{U96} proved that four formulations
of positive recursion, including the fold and unfold rules used
here, have the same typable pure terms. He separated positive
recursion from ordinary System~$F$ using $\two\two\K$, where
$\two=\lambda f x.f(fx)$~\cite[Lemma~2.2]{U96}.
In that example $\K$ has type $D$ by the fold above, and the two
numerals iterate first on $D$ and then on $T$.
An order-one typing appears in~\cite[Section~2.3]{U97}.

Urzyczyn's example of a strongly normalizing term outside
$\Fw$~\cite[Theorem~3.1]{U97} also applies a shared abstraction to
two arguments. Its abstraction $\lambda y.yyy$ contains $yy$,
which precludes a positive recursive typing~\cite[Example~4.1]{U96}.
We retain the sharing pattern and replace self-application by
nested calls. In his proof for $\two\two\K$,
Urzyczyn~\cite[Lemma~2.2, p.~200]{U96} observed how iteration
doubles the difference of two rightmost path lengths. We combine
this comparison
(see also~\cite[Appendix~B]{Peng}) with his notion of a path
owner~\cite[Lemma~2.1]{U97}. The interval bound holds at all kinds.
Section~\ref{sec:chains} uses it to classify a family containing~\eqref{eq:main}.

The Lean~4 proofs are at
{\small\url{https://github.com/Galuisss/positive-recursive-types-lean}}.

\section{Type assignment}\label{sec:syntax}

A term is a variable, an application or an abstraction. Application
associates to the left and arrows to the right. The scope of a
dot extends as far to the right as possible. Contexts assign one
type to each of finitely many distinct term variables.
All systems use the rules
\[
 \frac{x:A\in\Gamma}{\Gamma\vdash x:A}
 \qquad
 \frac{\Gamma\vdash L:A\to B\quad\Gamma\vdash N:A}{\Gamma\vdash LN:B}
 \qquad
 \frac{\Gamma,x:A\vdash L:B}{\Gamma\vdash\lambda x.L:A\to B}.
\]
Bound names are fresh and substitutions avoid capture. We write
$\typ(S)$ for the terms $L$ admitting some judgment
$\Gamma\vdash_S L:A$. A closed term can be typed in the empty
context by removing unused assumptions.

\paragraph{Positive recursion.}
Simple types are built from type variables and arrows. In $\Rec$
we also allow $T=\mu p.A$ when the path from the root of $A$ to
each free occurrence of $p$ takes an even number of left branches
at arrows. Write $T^\circ=A[T/p]$. The additional rules are
\[
 \frac{\Gamma\vdash L:T^\circ}{\Gamma\vdash L:T}
       \ \textsc{fold}
 \qquad
 \frac{\Gamma\vdash L:T}{\Gamma\vdash L:T^\circ}
       \ \textsc{unfold}.
\]
These act at the root of the conclusion type. We count their
occurrences in a derivation tree. The recursive type used by either
rule is $T$, compared as a finite expression up to renaming bound
variables. A derivation is \emph{one-way} if the set of recursive
types used by \textsc{fold} is disjoint from the set used by
\textsc{unfold}. Different types may use different directions.
We denote this restriction by $\Dir$, the restriction to unfolding
alone by $\Unf$, and simple typing by $\ST$.

\paragraph{Polymorphism.}
We use Curry-style $\Fw$ as in~\cite[Section~2]{U97}. Kinds and
their orders are given by
\[
 \kappa::=\ast\mid\kappa\Rightarrow\kappa,\qquad
 \ord(\ast)=0,\qquad
 \ord(\kappa\Rightarrow\nu)=\max\{\ord(\kappa)+1,\ord(\nu)\}.
\]
Constructors form the simply typed $\lambda$-calculus at these
kinds, with the additional ground constructions $A\to B$ and
$\forall X^\kappa.A$, where $A,B:\ast$. Types are constructors of
kind $\ast$. We omit the kind of a ground variable and write
$p(A,B)$ for $p\,A\,B$. The extra typing rules are
\[
 \frac{\Gamma\vdash L:A}{\Gamma\vdash L:\forall X^\kappa.A}
       \ (X\notin\fv(\Gamma))
 \qquad
 \frac{\Gamma\vdash L:\forall X^\kappa.A\quad P:\kappa}
      {\Gamma\vdash L:A[P/X]} .
\]
They are generalization and instantiation, respectively.
Constructor equality is $\beta$-conversion. We work with the
unique $\beta$-normal forms, normalizing again after substitution.
The usual normalization and confluence results for simply typed
terms apply by treating arrow and each quantifier as inert
operators, the latter taking a constructor abstraction.
In $F_i$ the order bound $i$ applies to every subconstructor,
quantified variable and instantiating constructor. Thus $F_0$ is
System~$F$. Each variable occurrence, application and abstraction
counts as one term node.

\subsection{Recovering the shared declaration}

A \emph{prefix} is the maximal initial list of universal
quantifiers, possibly empty. We will distinguish instantiation of
a prefix from substitution for the variables free in a declaration.
An \emph{external substitution} for $C$ is any kind-correct
simultaneous substitution on its free variables. In particular it
leaves the prefix of $C$ bound.

\begin{lem}[Generation]\label{lem:gen}
In $\Fw$ and each $F_i$ the following hold.
\begin{enumerate}
\item If $\Gamma\vdash\lambda x.L:S$, then
$S=\forall\vec p.(A\to B)$ and, with the prefix opened at fresh
variables, $\Gamma,x:A\vdash L:B$.
\item If $\Gamma\vdash LN:S$, then for some $A,B$ we have
$\Gamma\vdash L:A\to B$ and $\Gamma\vdash N:A$.
\item If $x:\forall\vec p.(A\to B)$ belongs to $\Gamma$ and
$\Gamma\vdash x:U\to V$, then $U=A\sigma$ and $V=B\sigma$
for a simultaneous substitution $\sigma$ for $\vec p$.
\end{enumerate}
\end{lem}

\begin{proof}
Constructor substitution in a typing derivation preserves the
judgment with all assumptions and the result type substituted.
This follows by induction, first freshening eigenvariables.
In a fragment we use substitutions within its order bound.
In particular, an adjacent generalization and instantiation on
the same term can be removed by performing the substitution
on the premise of the generalization. Its context is unchanged.

Consider the final string of type rules above the last term rule.
Eliminating adjacent pairs puts all instantiations before all
generalizations. In the abstraction case the term rule already
gives an arrow, so only generalizations remain. In the application
case take the premises of the term rule, retaining any local
constructor variables as fresh parameters. In the variable case
of part~3 the string must consume the entire prefix and end at
the exposed arrow. Composing the instantiations gives $\sigma$.
\end{proof}

\begin{lem}[Sharing]\label{lem:sharing}
Suppose $(\lambda x.L)(\lambda f.N)$ is typable and the body $L$
contains calls $xP_i$ to the displayed binder. There is a single
declaration $f:C$ in a typing of $N$ such that each $P_i$ has a
typing at $C\sigma_i$ for some external substitution $\sigma_i$.
The contexts for the $P_i$ may include their local bound variables.
\end{lem}

\begin{proof}
By Lemma~\ref{lem:gen} the redex gives a type $S$ with
$x:S$ in a typing of $L$ and $\lambda f.N:S$ in the surrounding
context. The latter judgment gives
$S=\forall\vec p.(C\to B)$ and a typing of $N$ with $f:C$.
At each indicated application in $L$, part~3 gives the argument
type $C\sigma_i$ by instantiating $\vec p$. These variables are
free parameters in the typing of $N$. Rename the prefix $\vec q$
of $C$ away from all the instantiating constructors. The variables
$\vec q$ remain bound in every $C\sigma_i$. We can place all free
constructor variables in a common kind context by weakening.
\end{proof}

\section{Two right spines}\label{sec:spines}

For a normal type $A$, follow the codomain of each arrow and skip
quantifiers until reaching a variable applied to zero or more
arguments. Let $h(A)$ count the arrows traversed and let $o(A)$
be the variable at which the path stops, with its binding site
remembered. Thus
\[
 \begin{array}{lll}
 h(X\vec P)=0, & h(A\to B)=1+h(B), &
 h(\forall X^\kappa.A)=h(A),\\
 o(X\vec P)=X, & o(A\to B)=o(B), &
 o(\forall X^\kappa.A)=o(A).
 \end{array}
\]
We call $o(A)$ the owner of the right spine, following
Urzyczyn~\cite[Lemma~2.1]{U97}. For
$C=\forall\vec q.(A\to B)$ set
\[
 \gap(C)=h(B)-h(A).
\]
The two owners of interest are read in $A$ and $B$ with $\vec q$
opened at fresh variables.

\begin{lem}[Persistence]\label{lem:rigid}
\leavevmode
\begin{enumerate}
\item For every constructor substitution $\sigma$,
$h(A\sigma)\ge h(A)$. If $o(A)$ is not replaced, the length
and owner are preserved.
\item Suppose $\Gamma$ contains $f:C$ and
$\Gamma\vdash fN_1\cdots N_m:U$. Then
\[
 h(U)+m\ge h(C).
\]
If $o(C)$ is free in $C$, equality holds and $o(U)$ is that
same free variable.
\end{enumerate}
\end{lem}

\begin{proof}
Substitution preserves every arrow and quantifier before the
terminal head. If this head survives, normalizing its arguments
cannot change its position. If the head is replaced, the new
normal form at that position can add further arrows.
For part~2, follow the function premises from the occurrence
of $f$ to the stated judgment. Each application removes one
arrow, generalization preserves length and instantiation can only
increase it. A free owner of $C$ remains free in the context
throughout. It cannot be generalized, so no instantiation along
this path can replace it.
\end{proof}

\subsection{The interval lemma}

For $r\ge 0$ put $\K_r=\lambda u v_1\cdots v_r.u$, so that
$\K_0=\I$ and $\K_1=\K$. We allow more generally a term of the form
\begin{equation}\label{eq:return}
 P=\lambda u v_1\cdots v_{r+j}.\,u N_1\cdots N_j
 \qquad(j\ge 0).
\end{equation}
The $j$ extra abstractions compensate for the $j$ arguments to
$u$. This will let us eliminate the unused argument of $\K$.

\begin{lem}[Interval]\label{lem:interval}
Suppose a context declaring $f:C$ types
\[
 f\,(f\,L_0\cdots L_e)
\]
and some context types a term $P$ of the form~\eqref{eq:return}
at $C\sigma$ for an external substitution $\sigma$. Then $C$
has an arrow under its prefix and
\begin{equation}\label{eq:interval}
       \min(e,r)\ \le\ \gap(C)\ \le\ \max(e,r).
\end{equation}
In particular, $e=r$ forces $\gap(C)=r$.
\end{lem}

\begin{proof}
If $C$ has a variable head under its prefix, using $f$ as a
function requires that head to be bound by the prefix. Otherwise
it stays free by Lemma~\ref{lem:rigid}. But such a bound head
survives every external substitution, whereas $P$ as an abstraction
must have an arrow under its prefix. Thus write
$C=\forall\vec q.(A\to B)$, with $\vec q$ fresh for $\sigma$.

Let $U$ be the argument type of the outer call. By
Lemma~\ref{lem:gen}, $U$ is an instance of $A$ obtained by replacing
$\vec q$. The inner call consumes $e+1$ arrows starting from $C$.
Consequently
\begin{equation}\label{eq:call}
 h(U)\ge h(A),\qquad h(U)+e\ge h(B).
\end{equation}
For the other judgment, open the prefix of $C\sigma$ and invert
the first abstraction of $P$. Its parameter $u$ is declared at
$A\sigma$. The remaining $r+j$ abstractions each contribute one
arrow to $B\sigma$. Opening any intervening prefixes with fresh
variables leaves the declaration of $u$ unchanged. Applying
Lemma~\ref{lem:rigid} to its $j$ arguments gives
\begin{equation}\label{eq:project}
 h(B\sigma)\ge h(A\sigma)+r\ge h(A)+r.
\end{equation}
We use the equality cases of these inequalities in opposite directions.

\smallskip
\noindent\emph{If $\gap(C)<r$, then $\gap(C)\ge e$.}
By~\eqref{eq:project}, $h(B\sigma)>h(B)$. Therefore $o(B)$ was
replaced by $\sigma$ and is free in $C$. It is also $o(C)$.
The inner call in~\eqref{eq:call} has exact length
$h(U)+e=h(B)$, giving the claim.

\smallskip
\noindent\emph{If $\gap(C)>e$, then $\gap(C)\le r$.}
By~\eqref{eq:call}, $h(U)>h(A)$. Therefore $o(A)$ is one of
$\vec q$. External substitution leaves this owner in place.
Once the prefix of $C\sigma$ is opened, this variable is free in
the declaration of $u$. Hence both inequalities in~\eqref{eq:project}
are equalities. It follows that
$h(B)\le h(B\sigma)=h(A)+r$.

\smallskip
Together the two implications are exactly~\eqref{eq:interval}.
\end{proof}

\subsection{The separating term}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The positive typing was given in the introduction. Suppose $M$ is
typable in $\Fw$. Invert the outer abstractions and apply
Lemma~\ref{lem:sharing} to its redex. There is a declaration
$f:C$ in a typing of $f((f(fa))b)$ for which $\I$ and $\K$ have
types $C\sigma_0$ and $C\sigma_1$. Apply Lemma~\ref{lem:interval}
twice to this same $C$.
\[
\begin{aligned}
 f\,(f\,a)       \quad &\text{and}\quad \I=\K_0
       &\quad e=r=0 &\quad\Longrightarrow\quad \gap(C)=0,\\
 f\,(f\,(f\,a)\,b) \quad &\text{and}\quad \K=\K_1
       &\quad e=r=1 &\quad\Longrightarrow\quad \gap(C)=1.
\end{aligned}
\]
This contradiction proves untypability.

After contraction we have $\lambda a b z.z(\W\I)(\W\K)$.
Set $\bot=\forall X.X$ and $H(X)=\bot\to X$. Declare $a,b,z$
at $\bot$, so each can be instantiated at any type.
In the first copy of $\W$ give $f$ type $\forall X.X\to X$
and start with $a:H(\bot)$. In the second give $f$ type
$\forall X.X\to H(X)$ and start with $a:\bot$. The subterm $f(fa)$
then has types $H(\bot)$ and $H^2(\bot)$, respectively. In each copy
pass $b:\bot$ and instantiate the last $f$ at the resulting type.
The two declarations admit $\I$ and $\K$, respectively, and $z$
can accept the two results.
\end{proof}

\begin{cor}[No erasure]\label{cor:no-erase}
Replacing $\K$ in~\eqref{eq:main} by
$\Q=\lambda u v w.u(\lambda t.v(wt))$ gives a separating term
in which every bound variable occurs between one and three times.
It still uses just one fold and one unfold.
\end{cor}

\begin{proof}
The second comparison above still applies, with
$r=j=1$ in~\eqref{eq:return}. For the positive typing let
$\iota=\alpha\to\alpha$, $T=\mu p.(\iota\to p)$ and $U=\iota\to T$.
Take $a:U$, $b:\iota$ and $z:U\to U\to U$.
For $u:U$ and $v,w:\iota$, the composition $\lambda t.v(wt)$
has type $\iota$. Fold $\lambda w.u(\lambda t.v(wt)):\iota\to T$
to $T$. Abstracting $v$ and $u$ now gives $\Q:U\to U$.
In $\W$ take $f:U\to U$ and unfold $(f(fa))b:T$ to $U$ for the
last call. Only $f$ and $x$ occur more than once.
\end{proof}

\section{How much recursion is necessary?}\label{sec:orientation}

The type $T=\mu p.(\iota\to p)$ plays two roles in~\eqref{eq:main}.
It lets $\K$ return an extra abstraction, and it lets $f(fa)$
accept an extra argument. We now show that some recursive type
must play both roles in every separation, in the precise sense of
the two rules in Section~\ref{sec:syntax}.

\begin{thm}[One-way use]\label{thm:oneway}
A derivation in $\Unf$ yields a System~$F$ typing of the same
pure term. A derivation in $\Dir$ yields an $\Fw$ typing of the
same pure term. In both translations the term variables of the
context can be kept in their original order.
\end{thm}

\begin{proof}
For the first claim, preserve arrows and send every atom and every
type with outermost constructor $\mu$ to $\bot$. The term rules
translate directly. At an unfolding the premise has translated
type $\bot$, so instantiate it with the translation of the
conclusion type.

For the second claim fix the set $\mathcal L$ of recursive types
folded anywhere in the given derivation. We will let a folded term
keep the entire type it had before folding. Two terms folded to the
same type may therefore have different translations. To handle a
function accepting either of them, we quantify over the constructor
describing its input.

For each type $A$ define a kind $k_A$ and a type $\ty{A}{p}$
depending on $p:k_A$. At atoms and types with outermost constructor
$\mu$, put $k_A=\ast$ and set
\[
 \ty{A}{p}=
 \begin{cases}
   p & \text{if $A$ is an atom or $A\in\mathcal L$},\\
   \bot & \text{otherwise}.
 \end{cases}
\]
For an arrow set
\begin{equation}\label{eq:read}
 k_{A\to B}=k_A\Rightarrow k_B,\qquad
 \ty{A\to B}{p}=\forall X^{k_A}.\,\ty{A}{X}\to\ty{B}{pX}.
\end{equation}
Here $X$ is fresh. Induction on the type shows that constructor
substitution acts on the parameter alone,
$(\ty{A}{p})\sigma=\ty{A}{p\sigma}$, and that convertible parameters
give convertible types. In this assertion $A$ and $\mathcal L$ belong
to the source system and are held fixed.

For each $x:A$ in the context choose any constructor $p_x:k_A$
and declare $x:\ty{A}{p_x}$. Induction on the given derivation
shows that each judgment $\Gamma\vdash L:C$ translates in this
context to $L:\ty{C}{q}$ for some $q:k_C$.

For a variable take $q=p_x$. In an application, let the function
have parameter $p$ and its argument parameter $s$. Instantiate
\eqref{eq:read} at $s$ and apply the term rule, giving parameter $ps$.
For abstraction over $x:A$, choose a fresh $X:k_A$ as its parameter.
If the body of type $B$ gives parameter $q$, abstract $x$ and
generalize $X$. This gives~\eqref{eq:read} with
$p=\lambda X^{k_A}.q$ by constructor $\beta$-conversion.

At a fold to $T\in\mathcal L$, take the translated type of the
premise itself as the new ground parameter. At an unfold from $T$,
one-way use implies $T\notin\mathcal L$. The translated premise has
type $\bot$ and can be instantiated at $\ty{T^\circ}{q}$ for any
$q:k_{T^\circ}$. Every kind has a closed constructor, obtained from
$\bot$ by constant functions. This also supplies the initial
choices for all assumptions.
\end{proof}

\begin{cor}\label{cor:min}
In every $\Rec$ derivation of a term outside $\typ(\Fw)$, some
recursive type is both folded and unfolded. Such a term contains a
$\beta$-redex. The three lower bounds are attained simultaneously
by~\eqref{eq:main} and by the term of Corollary~\ref{cor:no-erase}.
\end{cor}

\begin{proof}
The first assertion is the contrapositive of
Theorem~\ref{thm:oneway}. Every $\beta$-normal term has a
System~$F$ typing. Declare each variable at $\bot$. At a neutral
term $xN_1\cdots N_s$, type the arguments by induction and
instantiate $x$ at the arrow type accepting them in order and
returning any prescribed result. At an abstraction use the ordinary
arrow rule. The terms displayed above each have only the redex
binding $x$.
\end{proof}

\paragraph{The converse separation.}
The familiar example $\lambda x.xx$~\cite[Example~4.1]{U96} has
type $\bot\to\bot$ in $F$, by using $x:\bot$ at $\bot\to\bot$
and at $\bot$. Here is a direct proof of its untypability in $\Rec$.
Interpret types in $\{0<1\}$, giving variables arbitrary values,
interpreting an arrow by the complement of its domain and setting
\[
 \mathopen{[\![}\mu p.A\mathclose{]\!]}_\rho
   =\mathopen{[\![} A\mathclose{]\!]}_{\rho[p:=0]} .
\]
By induction the interpretation is monotone in positive variables
and antitone in negative ones. At a recursive binder the bound
coordinate is fixed at zero. For every monotone map $g$ of this
two-element chain we have $g(g(0))=g(0)$. Thus the substitution
lemma for this interpretation gives equal values to $T$ and
$T^\circ$. Every use of $x$ has the value of its declaration, whereas
$xx$ would give its two occurrences types $A\to B$ and $A$ of
opposite values. This proves the converse separation and hence
incomparability.

\section{Finite sequences of calls}\label{sec:chains}

For finite lists $E=(e_1,\ldots,e_k)$ and $R=(r_1,\ldots,r_l)$
of nonnegative integers, write $L\,b^{[e]}$ for $L$ applied to
$e$ copies of $b$. Define
\begin{equation}\label{eq:family}
 \begin{aligned}
 S_0&=a, & S_i&=(fS_{i-1})\,b^{[e_i]} \quad (1\le i\le k),\\
 \W_E&=\lambda f.fS_k, &
 M_{E,R}&=\lambda a b z.\,
     (\lambda x.z(x\K_{r_1})\cdots(x\K_{r_l}))\,\W_E .
 \end{aligned}
\end{equation}
An entry of $E$ counts additional arguments supplied after a call.
An entry of $R$ counts arguments discarded by a projection.
Taking $E=R=(0,1)$ gives~\eqref{eq:main}.
Call a list \emph{constant} if it has at most one distinct entry,
and write $\cond ER$ if $e\le r$ for all $e\in E$ and $r\in R$.
This convention includes empty lists.

\begin{thm}[Classification]\label{thm:chains}
Every $M_{E,R}$ is closed, has exactly one redex and admits a
positive recursive typing using $\sum_j r_j$ folds and $\sum_i e_i$
unfolds of $T=\mu p.(\iota\to p)$. Its one-step reduct has a
System~$F$ typing. The conditions in Table~\ref{tab:classes} are
necessary and sufficient for typing the original term.
\end{thm}

\begin{table}[ht]
\centering
\caption{Typability of the terms in~\eqref{eq:family}.}\label{tab:classes}
\begin{tabular}{@{}ll@{}}
\toprule
System & Condition\\
\midrule
Simple types & The concatenation of $E$ and $R$ is constant\\
$F=F_0$ & $R$ is constant or $\cond RE$\\
$F_i$ for $i\ge1$, and $\Fw$ &
  $E$ or $R$ is constant, or $\cond ER$ or $\cond RE$\\
$\Rec$ & All $E,R$\\
\bottomrule
\end{tabular}
\end{table}

For two nonconstant lists, the obstruction in $\Fw$ is precisely
that $[\min E,\max E]$ and $[\min R,\max R]$ overlap in an interval
of positive length. A common endpoint is allowed. The smallest
members outside $\typ(\Fw)$ have 27 nodes.

\subsection{The recursive and simple typings}

The two sides of the redex in~\eqref{eq:family} are normal, and
all variables are bound. For the $\Rec$ typing, use $T,D,a,b$
as in the introduction, $f:D$, $x:D\to T$, and let $z$ accept
$l$ arguments of type $T$ and return $T$.
To give $\K_r$ type $D$, start with $u:T$. Abstract each of its
$r$ unused parameters at type $\iota$, folding the resulting
$\iota\to T$ back to $T$ each time. To give $S_i$ type $T$,
unfold once before each application to $b$. This gives the
specified counts, including zero for empty lists.

For simple types let the declaration of $f$ be $A\to B$, as
forced by its final call. Every $S_i$ must have type $A$.
Thus $h(B)=h(A)+e_i$ at every step. Moreover, the type of $x$
must be $(A\to B)\to B$, so each $\K_{r_j}$ has type $A\to B$
and $h(B)=h(A)+r_j$. Conversely, if all entries equal $d$, take
$A$ to be an atom and $B$ the type of a function on $d$ arguments
of type $A$ returning $A$. Declare $a,b$ at $A$ and let $z$
accept $l$ arguments of type $B$. This types the term, taking
$d=0$ if both lists are empty.

\subsection{Necessary conditions for polymorphic typing}

By Lemma~\ref{lem:sharing}, the declaration $f:C$ admits
$\K_r:C\sigma_r$ for each $r\in R$. For each $e_i\in E$, the term
$fS_i$ occurs in $\W_E$, either in $S_{i+1}$ or in the last call.
Its inner call has $1+e_i$ arguments. If both lists are nonempty,
Lemma~\ref{lem:interval} gives a single integer $d=\gap(C)$ with
\begin{equation}\label{eq:cuts}
     \min(e,r)\le d\le\max(e,r)
     \qquad(e\in E,\ r\in R).
\end{equation}
If $E$ has entries on both sides of $d$, then every entry in
$R$ equals $d$. If $E$ lies weakly below $d$ and has some entry
strictly below $d$, then every entry of $R$ is at least $d$.
The symmetric statement holds when $E$ lies weakly above $d$.
The remaining possibility is that every entry in $E$ equals $d$.
This proves the necessary condition for $\Fw$. If a list is
empty, that condition already holds.

\begin{lem}[Ground instantiation]\label{lem:ground}
In a System~$F$ typing, if some $e\in E$ and $r\in R$ satisfy
$e<r$, then every entry of $R$ equals $r$.
\end{lem}

\begin{proof}
Write $C=\forall\vec q.(A\to B)$ as before. Freshen $\vec q$ and
the local eigenvariables away from the images of $\sigma_r$.
Apply $\sigma_r$ to the entire derivation of the nested call
belonging to $e$, including its context. Its declaration for $f$
is now $C\sigma_r$. If the outer call accepts type $U$,
\eqref{eq:call} and~\eqref{eq:project} give
\[
 h(U)\ \ge\ h(B\sigma_r)-e
       \ \ge\ h(A\sigma_r)+r-e
       \ >\ h(A\sigma_r).
\]
Thus $o(A\sigma_r)$ is some $q$ in the prefix $\vec q$. Invert
$\K_r:C\sigma_r$ at the fresh prefix. The variable returned by
$\K_r$ has declaration $A\sigma_r$ with free owner $q$. By
persistence, $B\sigma_r$ has that same owner and length
$h(A\sigma_r)+r$.

In $F$ the head at the end of a path is a leaf. A substitution
for a free variable of $C$ cannot introduce a leaf bound by
$\vec q$, since it avoids capture. Hence $o(A)=o(B)=q$ already.
Both lengths are preserved by every external substitution.
Inverting $\K_{r'}:C\sigma_{r'}$ for each $r'\in R$ now gives
$r'=h(B)-h(A)=r$.
\end{proof}

It follows that either $R$ is constant or $\cond RE$. At higher
kinds a free head can conceal a bound variable among its arguments.
For example, a substitution for $p$ can expose $X$ in
$\forall X.p(X,X)$. We use this possibility next.

\subsection{Realizing every feasible difference}\label{sec:realize}

Fix $d\in\N$ satisfying~\eqref{eq:cuts}. The four cases below
each give a declaration $C$ with $\gap(C)=d$. Each condition
on $e$ ranges over $E$ and each condition on $r$ ranges over $R$,
independently.

Declare $a,b,z$ at $\bot$ and again put $H(X)=\bot\to X$.
If $C$ uses a free constructor $p:\ast\Rightarrow\ast\Rightarrow\ast$,
generalize $p$ after abstracting $f$ in $\W_E$. Give $x$ the
resulting type. Each $x\K_r$ may then instantiate $p$
independently, and $z$ can be instantiated to accept all $l$
results in order. We specify the typing of the successive calls
and the instance for each projection. In all cases the last call
$fS_k$ takes the type reached by $S_k$.

\paragraph{Every $r$ equals $d$.}
Take $C=\forall X.X\to H^d X$, a type of $\K_d$. Start with
$a:H^s\bot$, where $s$ is the sum of the entries of $E$.
Each call adds $d$ arrows and passing $e_i$ copies of $b$ consumes
$e_i$. After step $i$ there are $i\cdot d+\sum_{t>i}e_t$ arrows
left. This also proves the one-step assertion for arbitrary $E,R$,
since contraction gives
\[
 \lambda a b z.\,z(\W_E\K_{r_1})\cdots(\W_E\K_{r_l})
\]
and each copy of $\W_E$ may now choose its own $d=r_j$.

\paragraph{Every $r\le d$ and every $e\ge d$.}
Take $C=\forall X.\bot\to H^d X$. To type $\K_r$ at $C$,
instantiate the returned variable of type $\bot$ at $H^{d-r}X$,
then abstract its $r$ extra parameters at $\bot$.
At step $i$ take $X=H^{e_i-d}\bot$. This gives $S_i:\bot$.
The last call may take $X=\bot$. This case also uses only $F$.

\paragraph{Every $e\le d$ and every $r\ge d$.}
Take $C=\forall X.X\to H^d(p(X,X))$. Starting at $a:\bot$,
the step from $S_{i-1}:A$ gives $S_i:H^{d-e_i}(p(A,A))$.
For $\K_r$ choose $p=\lambda u v.H^{r-d}u$. The specialized type
is $\forall X.X\to H^r X$.

\paragraph{Every $e$ equals $d$.}
Here the projections can fall on either side of $d$. We use two
ground parameters, varying in opposite directions. Put
\[
 \begin{aligned}
 L(X,Y)&=p(X,p(Y,Y)), & J(X,Y)&=p(p(X,X),Y),\\
 C&=\forall X Y.\,L(X,Y)\to H^d(J(X,Y)).
 \end{aligned}
\]
Take $X_0=Y_k=\bot$ and define
\[
 X_{i+1}=p(X_i,X_i),\qquad Y_i=p(Y_{i+1},Y_{i+1})
       \qquad(0\le i<k).
\]
Then $J(X_i,Y_i)=L(X_{i+1},Y_{i+1})$. Instantiate $a$ at
$L(X_0,Y_0)$. At step $i+1$, instantiate $f$ at $X_i,Y_i$. The
$d$ extra applications remove $H^d$ from $H^d(J(X_i,Y_i))$,
giving $S_{i+1}:L(X_{i+1},Y_{i+1})$.
For $\K_r$ choose
\[
 p=\begin{cases}
   \lambda u v.H^{r-d}u & r\ge d,\\
   \lambda u v.H^{d-r}v & r<d .
 \end{cases}
\]
In the first case $L=H^{r-d}X$ and $J=H^{2(r-d)}X$. In the second
$L=H^{2(d-r)}Y$ and $J=H^{d-r}Y$. Thus $H^d J=H^r L$ in both
cases, precisely the type equality needed for $\K_r$.

\medskip
The first two constructions use only $F$. Each of the last two
quantifies one binary operator in addition to ground variables,
so $F_1$ suffices. For $\cond RE$ choose $d$ between $R$ and $E$
and use the second construction in $F$. For $\cond ER$ choose
$d$ between $E$ and $R$ and use the third in $F_1$. A cut always
exists, for instance the maximum of the lower list with zero
adjoined. When $R$ or $E$ is empty, the first or fourth construction,
respectively, realizes every $d\ge 0$. This proves
Theorem~\ref{thm:chains} and the following refinement.

\begin{cor}\label{cor:exact}
For nonempty $E,R$, the possible values of $\gap(C)$ in
Lemma~\ref{lem:sharing} for $M_{E,R}$ are exactly the integers
in the intersection of the intervals~\eqref{eq:cuts}. Every such
value occurs at order one.
\end{cor}

\subsection{Three strict increases}

\begin{cor}\label{cor:tiers}
For the restrictions of positive recursion in Section~\ref{sec:syntax}
we have
\[
 \typ(\ST)\subsetneq\typ(\Unf)\subsetneq\typ(\Dir)
    \subsetneq\typ(\Rec),\qquad
 \typ(\Unf)\subseteq\typ(F),\qquad
 \typ(\Dir)\subseteq\typ(F_1).
\]
The last inclusion fails with $F$ in place of $F_1$.
\end{cor}

\begin{proof}
The first three inclusions follow by allowing more rules.
With neither rule, each outermost recursive subexpression can be
replaced by an atom, giving a simple typing.
Theorem~\ref{thm:oneway} gives the bounds $F$ for $\Unf$ and
$\Fw$ for $\Dir$. For the last inclusion we use the
typability collapse~\cite[Theorem~1.1]{Peng}, which sends every
$\Fw$ typing to an $F_1$ typing of the same pure term and preserves
the length of the term context.

Table~\ref{tab:steps} gives the strictness witnesses, in order.
The counts are for the explicit recursive derivations in
Theorem~\ref{thm:chains}. The first term has a typing by unfolding
alone but no simple typing. The second has a typing by folding
alone but no $F$ typing, excluding every derivation by unfolding
alone. The third is $M$, excluded from $\Dir$ by
Corollary~\ref{cor:min}.
\end{proof}

\begin{table}[ht]
\centering
\caption{Successive separations using the same type $\mu p.(\iota\to p)$.}
\label{tab:steps}
\begin{tabular}{@{}cccccc@{}}
\toprule
$E$ & $R$ & Folds & Unfolds & Typable in & Untypable in\\
\midrule
$(0,1)$ & $(0)$ & 0 & 1 & $\Unf$, $F$ & $\ST$\\
$(0)$ & $(0,1)$ & 1 & 0 & $\Dir$, $F_1$ & $F$\\
$(0,1)$ & $(0,1)$ & 1 & 1 & $\Rec$ & $\Fw$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Size within the family.}
The node count is
\[
 |M_{E,R}|=10+2k+2\sum_i e_i+5l+\sum_j r_j .
\]
Indeed each step forming $S_i$ adds $2+2e_i$ nodes and each
new argument $x\K_{r_j}$ adds $5+r_j$ including the application
to it. Outside $\typ(\Fw)$ both lists must be nonconstant.
Thus $k,l\ge 2$ and both sums are at least one, giving 27 nodes
at minimum. Equality occurs precisely when each list is a
permutation of $(0,1)$.

\section{Formal verification}\label{sec:lean}

We used Lean~4.36.0 with the standard library.
The term syntax is shared by all systems and uses de Bruijn
indices. The recursive system has a second presentation recording
the lists of types folded and unfolded, with multiplicities.
Forgetting the lists and decorating any given derivation establish
the equivalence of the two presentations.

The formalization of $\Fw$ uses intrinsically kinded constructors
with an explicit conversion rule. A parallel reduction argument
gives injectivity of arrows and universal quantification modulo
conversion. The length argument can then proceed without a
normalization algorithm. Interpret the ground kind by pairs
of natural numbers, higher kinds by function spaces and every free
variable by the constant zero of its kind. An arrow with domain
value $(a,a')$ and codomain value $(b,b')$ returns $(b+1,a)$.
A quantifier evaluates its body with the bound variable set to
zero. On normal types these two coordinates read the right-spine
length and the length in the first domain, with zero for a
missing domain. For $C=\forall\vec q.(A\to B)$ this gives
\[
 \mathsf{height}(C)=1+h(B),\qquad \mathsf{domain}(C)=h(A).
\]
Thus $\mathsf{height}(C)=\mathsf{domain}(C)+d+1$ is equivalent to
$\gap(C)=d$. The formal proof of Theorem~\ref{thm:main} compares
the differences $1$ and $2$, counting the exposed arrow itself.
In \texttt{TLCA5.interval\_for} the inner call has $m=e+1$
arguments. The bounds on $\mathsf{height}(C)$ are written
without subtraction as
\[
 \mathsf{domain}(C)+\min(m,r+1)\quad\text{and}\quad
 \mathsf{domain}(C)+\max(m,r+1).
\]

To track which substitution can increase a coordinate, the
formal proof uses a four-place logical relation. The four
evaluations are the original, the external substitution alone,
opening one quantifier alone, and the external substitution with
that quantifier opened at a marker. At the ground kind the marker
is $(\bot\to\bot)\to\bot$, with value $(1,1)$. At higher kinds
it is the corresponding constant function. The relation on each coordinate is
\[
 a\le c\quad\text{and}\quad
 (a<c\ \Longrightarrow\ a=b\ \text{and}\ b<d)
\]
for the four values $a,b,c,d$ in that order. At a function kind
related arguments must give related results. The external
variables have zero in the first and third positions. The opened
variable has zero in the first two positions and the marker in
the fourth. The constructor rules preserve this relation, since
arrows copy one coordinate and increment another. This is the
formal counterpart of the two uses of persistence in
Lemma~\ref{lem:interval}.

In the namespace \texttt{TLCA5}, \texttt{separation} and
\texttt{converse} establish incomparability. The proofs of
\texttt{lower\_bounds}, \texttt{sharp} and \texttt{non\_erasing}
cover the rule counts, the redex bound for open as well as closed
terms, and both witnesses. The translations are
\texttt{Unfold.translate} and \texttt{OneWay.one\_way}. The
\texttt{Chains} namespace covers the classification, the one-step
reduction and the 27-node bound including all equality cases
(\texttt{minimum\_iff}).

For Corollary~\ref{cor:exact}, \texttt{Chains.AtGap} records a
typing of the two sides of the redex sharing a type $S$. It
retains the declaration used to abstract $f$ before generalizing
to $S$, so that the prescribed difference is measured before
specialization. Theorem \texttt{Chains.gap\_iff} characterizes
these typings at order one by~\eqref{eq:cuts}. The general passage from $\Fw$ to $F_1$ in
Corollary~\ref{cor:tiers} uses the separately formalized theorem
of~\cite{Peng}.

The Lean kernel and Nanoda replayed the exported declarations
with only \texttt{propext} and \texttt{Quot.sound} as axioms.


\begin{thebibliography}{9}

\bibitem{Mendler}
Paul Francis Mendler.
\href{https://nuprl-web.cs.cornell.edu/documents/Mendler/InductiveDefinition.pdf}%
{\emph{Inductive Definition in Type Theory}}.
Cornell University, Technical Report 87-870, September 1987.

\bibitem{Peng}
Xuyang Peng.
Collapse and separation in the System~$\Fw$ typability hierarchy.
Preprint, \href{https://hexagonmath.org/2612.01358v1}{\mbox{HexagonMath} 2612.01358v1}, 2026.
\href{https://github.com/Galuisss/fomega-typability-lean}{Lean verification}.

\bibitem{TLCA}
Pawe{\l} Urzyczyn.
\href{https://tlca.di.unito.it/opltlca/opltlcasu12.html}{Problem~5},
\emph{TLCA List of Open Problems}, submitted in 1993.

\bibitem{U96}
Pawe{\l} Urzyczyn.
Positive recursive type assignment.
\emph{Fundamenta Informaticae} 28(1--2), 197--209, 1996.
\doi{10.3233/FI-1996-281213}.

\bibitem{U97}
Pawe{\l} Urzyczyn.
Type reconstruction in $\Fw$.
\emph{Mathematical Structures in Computer Science} 7(4), 329--358, 1997.
\doi{10.1017/S0960129597002302}.

\end{thebibliography}
\end{document}